\documentclass[11pt]{article}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\ThetaBody}{\operatorname{TH}}
\newcommand{\HH}{\mathcal H}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle#1|}
\title{Exact heralded quantum recovery after erasures\\[3pt]
\large The theta body and a five-slot obstruction to finite attainment}
\author{Research directed by John Tripodo}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
A sender distributes one unknown quantum state among finitely many slots.
A receiver knows which slots survived and may declare failure. Whenever
the receiver declares success, recovery must be exact. We characterize the
closure of the vectors of conditional success probabilities, allowing
arbitrary finite slot dimensions. It is the Lov\'asz theta body of the
graph joining disjoint survivor sets, for every message dimension at
least two. Every strict reduction of a feasible vector is attained.
The construction localizes a finite list of unitaries by permutations
of finite registers, then cancels the decoding errors coherently.
For five cyclic pairs we give explicit positive weights for which the
supremum is unattainable in every finite dimension. Such weights can
approach the uniform distribution, where we obtain the supremum
$1/\sqrt5$ and leave exact finite attainment open.
\end{abstract}

\section{The recovery region}
Suppose five memories are arranged in a ring and only a random adjacent
pair survives. Two disjoint pairs cannot both be guaranteed to recover
the message. A deterministic family of winning pairs can cover at most
two of the five. Yet finite codes can exceed $2/5$ on average, even if
a declared success must transmit an entangled input without error.

Alhejji, Lordi, Baraskar, Shlosberg and Knill~\cite{AL} identified
the relevant graph. Their exclusivity argument gives the upper bound
used here. They raised both the possibility of nonclosure and the
question of saturation for the pentagon. We establish the converse
in closure and distinguish the supremum from a maximum.

Let $L=\mathbb C^d$, $d\ge2$. Fix $n\ge1$ and a finite list of
nonempty masks $A_i\subseteq[n]$, $1\le i\le m$. An encoder is an
isometry $W:L\to\bigotimes_s S_s$ with finite-dimensional slots.
For each mask, a trace-nonincreasing completely positive map
$\mathcal D_i$ acts on $S_{A_i}=\bigotimes_{s\in A_i} S_s$.
The vector $q$ belongs to $\QQ$ if a common encoder and these maps satisfy
\[
 \mathcal D_i\big(\tr_{A_i^c} W\rho W^*\big)=q_i\rho
 \qquad\text{for every density matrix }\rho .
\]
This identity extends by linearity to inputs with a reference.
The maps are successful branches of instruments. We consider chosen
decoders, which may thin their successes. The coordinatewise best
scores for a fixed encoder are a different object. A lost environment
can be allowed without changing $\QQ$ by purifying into an extra
factor of slot one and ignoring it in the decoders.

Let $G$ have one vertex per mask, with $i\sim j$ when $A_i\cap A_j$
is empty. We use orthogonality on edges~\cite{Lovasz,CSW}. The theta
body consists of $p_i=|\langle r_i,v\rangle|^2$ for unit vectors
$v,r_i$ with $r_i\perp r_j$ on edges. Equivalently there is a Hermitian
positive semidefinite Gram matrix $G'$ indexed by a handle $*$ and
the vertices, with
\[
 G'_{**}=1,\qquad G'_{*i}=G'_{ii}=p_i,\qquad
 G'_{ij}=0\quad(i\sim j).
\]
Use the projections of $v$ onto the rays for Gram vectors. Conversely
normalize each nonzero vertex vector and use fresh orthogonal
directions for zeros. The feasible matrices form a compact set.
Mixing each ray with a private orthogonal direction proves downward
closure.

\begin{theorem}\label{main}
For every such list and every $d\ge2$,
$\overline{\QQ}=\ThetaBody(G)$. If $p\in\ThetaBody(G)$ and, for each $i$, either
$q_i=0$ or $0<q_i<p_i$, then $q\in\QQ$. Consequently
\[
 \sup_{q\in\QQ} w\cdot q=\max_{p\in\ThetaBody(G)} w\cdot p
\]
for any real weights. In particular this optimizes success for any
input-independent distribution of erasures, including correlated ones.
\end{theorem}

Only the probabilities are approximated. Each positive success branch
after repair is exact. Ahmed and Smith~\cite{AS} also treat approximate
output states in their bound for fixed-size subsets. The abstract graph
model provides no subsystem on which a receiver can act.
Sections~\ref{local} and~\ref{repair} supply that missing step.

\section{The upper bound}\label{upper}
We recall the argument of~\cite[eqs.~(5)--(6)]{AL} in support-projection
form. Combine the success Kraus operators into a contraction $K_i$
with a discarded index register. Tensor identities on other slots are
implicit. Since the successful channel on a Bell pair has a rank-one
output when nonzero, $K_i W x=x\otimes\kappa_i$ with a fixed vector of
squared norm $q_i$. For disjoint masks, the two operations commute up
to output ordering. Joint success must vanish on the code. Otherwise
it would have the form $x\otimes\alpha$ at one output and
$x\otimes\beta$ at the other, with fixed remainders. Contract the
first output against any vector orthogonal to $x$ and vary $x$ to get
$\beta=0$.

Write $\psi$ for the normalized encoded Bell vector. The effects
$K_i^*K_i$ on disjoint masks commute, so their support projections
$P_i$ satisfy $P_iP_j\psi=0$ on edges. The Gram vectors
$\psi,P_i\psi$ witness a theta point dominating $q$. Downward closure
proves the upper bound.

\section{Localizing unitaries on overlapping masks}\label{local}
The next construction distributes a small logical workspace among the
slots. The consistency condition concerns only disjoint masks.

\begin{lemma}\label{loc}
Let $\HH$ be finite dimensional. Assign to each mask a finite list
of unitaries on $\HH$, with those for disjoint masks commuting
elementwise. Given $\delta>0$, there exist finite slots, an inaccessible
factor $\HH$, and an isometry $T:\HH\to(\bigotimes_s S_s)\otimes\HH$
such that every listed $a$ for $A_i$ admits a permutation unitary
$V_{i,a}$ acting only there, with $\|V_{i,a}T-Ta\|<\delta$.
\end{lemma}
\begin{proof}
For $a$ assigned to $A_i$, write $a[i]$ for the tuple with coordinate
$a$ at each $U\supseteq A_i$ and identity elsewhere, indexed by all
subsets of $[n]$. Let $\Gamma$ be the subgroup generated by these tuples.
Every $g\in\Gamma$ has $g_\emptyset=I$, and $g_{U\setminus A_i}$
commutes with $a$, by checking generators. Store in slot $s$ one
register for each $U\ni s$. Its ideal label is
\[
 \ell_{s,U}(g)=g_{U\setminus\{s\}}^{-1}g_U .
\]
Products along any increasing chain adding one element at a time
telescope. Under $g\mapsto a[i]g$ only coordinates $s\in A_i\subseteq U$
need change. At such a coordinate the update is left multiplication
by $b^{-1}ab$, where $b$ is the ordered product of labels along a
fixed chain from $U\setminus A_i$ to $U\setminus\{s\}$. Indeed the
omitted prefix commutes with $a$. All controls belong to $A_i$ and
none is updated.

We discretize in the Frobenius metric. For $0<t<1$, set
$h_U=t^{n+1-|U|}$ and use in each register a largest set of points at pairwise distances
at least $t h_U$ in the unitary group. For a net of minimum spacing
$\xi$ every left translate admits a matching back to the net with
distances $<\xi$. Otherwise Hall's theorem gives a subset of the
translate with fewer neighbors than elements. Replacing its neighbors
by that subset contradicts maximal cardinality. Thus each update,
conditional on the unchanged controls, can be rounded to a permutation
of net points. The Cartesian product $X$ of the nets has cardinality
polynomially bounded in $1/t$ by Euclidean ball packing with fixed
dimensions. Slots have the corresponding product bases.

Let $B_R$ consist of strings $z\in X$ within $R h_U$ in every
coordinate of the same ideal string $\ell(g)$ for some $g$.
For $R\le1$ the rounded permutation $\pi$ for $a$ maps $B_R$ into
$B_{R+(2n+1)t}$. Indeed each of the at most $n-1$ control factors
differs from its ideal value by at most $Rt h_U$. Telescoping unitary
products bounds the conjugation error by $2nRt h_U$, and the rounding
adds at most $t h_U$.

Starting at $R=t$, where $B_R$ is nonempty by maximality, take steps
of $(2n+1)t$ up to one. Some consecutive cardinality ratio is
$1+o(1)$ as $t\downarrow0$, since the product is polynomially bounded
over order $1/t$ steps. For the earlier set $B$ in that step,
$|\pi B\triangle B|=o(|B|)$ simultaneously for every listed update.

Write $u(z)$ for the product along a fixed chain from $\emptyset$
to $[n]$. Define the isometry
\[
 T y=|B|^{-1/2}\sum_{z\in B}\ket z\otimes u(z)^{-1}y .
\]
For $z\in B$, $u(z)$ differs from $g_{[n]}$ by at most $nt$ and
$u(\pi z)$ differs from $a g_{[n]}$ by at most $nt$, using the
chosen radii. On common strings the coefficient error before scaling
is thus at most $2nt\|y\|$. The remaining strings contribute at most
$|\pi B\triangle B|\|y\|^2/|B|$ to squared error. This proves the lemma.
\end{proof}

\paragraph{From permutations to approximate extraction.}
Fix unit rays $r_i$ and handle $v$ witnessing $p$, and let $E_i$ be
the ray projections. On $\HH=\operatorname{span}(v,r_1,\ldots,r_m)
\otimes L$ use the controlled operations
$C_i(a)=E_i\otimes a+(I-E_i)\otimes I$. Controls for disjoint masks
are orthogonal. Apply Lemma~\ref{loc} to diagonal signs
$a_\epsilon=\operatorname{diag}(\epsilon_1,\dots,\epsilon_d)$,
$\epsilon_j=\pm1$, and swaps $b_j$ of $j$ and $1$.
For their local permutations $V_{i,a}$ form
\[
 N_{ij}=2^{-d}\sum_\epsilon\epsilon_j V_{i,a_\epsilon},\qquad
 D_i=\sum_j\ket j\otimes V_{i,b_j} N_{ij}.
\]
Bessel's inequality for the orthonormal sign functions gives
$\sum_j\|N_{ij}y\|^2\le\|y\|^2$, so $D_i$ is a contraction. The
corresponding ideal averages are $E_i\otimes\ket j\bra j$. Thus
\[
 \left\|D_iT-(I_L\otimes T)
 \sum_j\ket j\otimes E_i\otimes\ket1\bra j\right\|\le 2\sqrt d\,\delta
\]
by applying the lemma first to the signs and then to each swap.
Take $Wx=T(v\otimes x)$,
$\eta_i=T(E_i v\otimes\ket1)$ and $Y_ix=x\otimes\eta_i$.
We have $\|\eta_i\|^2=p_i$ and, with $\varepsilon=2\sqrt d\,\delta$,
\[
 \|D_iW-Y_i\|\le\varepsilon,\qquad
 \|D_jY_i\|\le\varepsilon\quad(i\sim j),
\]
where $D_j$ leaves the extracted message untouched. The latter estimate
uses $E_j E_i=0$. Both estimates are needed for exact repair.

\section{Exact simultaneous repair}\label{repair}
\begin{proof}[Proof of the converse in Theorem~\ref{main}]
The empty list is trivial. For each clique $C$ let $D_C$ be the
product of the extractions on its pairwise disjoint masks, with
output registers indexed by $C$. Let $\omega$ be the maximum clique
size and $\lambda=\varepsilon^{1/(\omega+1)}$, taking
$0<\varepsilon<1$. Introduce components
\[
 W_C=(-1/\lambda)^{|C|}
 \left(D_CW-\sum_{j\in C}D_{C\setminus\{j\}}Y_j\right),
 \qquad W_\emptyset=W .
\]
The bracket has norm at most $\varepsilon$ for a singleton.
For larger cliques $\|D_C W\|\le2\varepsilon$ by applying the two
estimates to the first two extractions. Every summand has norm at
most $\varepsilon$. Hence $\|W_C\|\le(\omega+2)\lambda$ for $C\ne
\emptyset$.

Enlarge slot $s$ by a direct summand tagged $i$ for each $i$ with
$s\in A_i$. This summand copies $S_s$, also carrying a copy of $L$
if $s=\min A_i$. Store $W_C$ with tag $i$ on all of $A_i$ for each
$i\in C$, using original summands elsewhere. Distinct tag patterns
are orthogonal. Thus $\widehat W=\bigoplus_C W_C$ has norm $M$ with
$1\le M^2\le1+O(\lambda^2)$ for a fixed mask list. Complete
$\widehat W/M$ to an isometry by adding
$(I-\widehat W^*\widehat W/M^2)^{1/2}$ in a failure summand on
every slot, carrying $L$ on the first slot and fixed unit vectors
elsewhere, including the environment.

Decoder $i$ applies the row contraction
$(1+\lambda^2)^{-1/2}[D_i,\lambda I]$ on the original and fully
$i$-tagged patterns of $A_i$ and vanishes on all other patterns.
The two domains have a common output $L\otimes S_{A_i}$.
Nonempty masks kill the failure sector. The surviving components pair
as $C,C\cup\{i\}$ where $i\notin C$ and $C\cup\{i\}$ is a clique.
Outside $A_i$ the patterns agree. Before common normalization,
\[
 D_iW_C+\lambda W_{C\cup\{i\}}=(-1/\lambda)^{|C|} D_CY_i .
\]
All terms with unwanted logical dependence cancel. The right side
sends $x$ to $x$ tensored with a fixed vector. Distinct $C$ give
orthogonal outside patterns, so the empty term alone guarantees
probability at least $p_i/[M^2(1+\lambda^2)]$ after discarding the
auxiliary registers. Choose $\varepsilon$ small and thin locally
to reach any prescribed strict reductions. Compactness and continuity
give the closure and objective statements.
\end{proof}

\section{A pentagon with an unattainable optimum}\label{pent}
Number five slots modulo five and let $A_i=\{i,i+1\}$.
Disjoint windows have indices differing by two. Write $\theta(w)$
for the maximum of $w\cdot p$ on the theta body.
We exhibit a supporting hyperplane, its unique point of contact,
and an arithmetic obstruction to attaining it. Divide the weights
by their sum for a probability distribution.

\begin{theorem}\label{curve}
Let $0<s<1$, $b=1+s$ and
\[
 w_0=\frac{b(1-s)}{4s},\qquad w_{\pm1}=1,\qquad w_{\pm2}=\frac{b^3}{8s}.
\]
Then
\[
 \theta(w)=\frac{b(1+3s)}{4s},\qquad
 (p_0,p_1,p_2)=\frac1{1+3s}\left(1-s,\frac{b^2}{2},\frac{4s}{b}\right),
 \quad p_{-i}=p_i
\]
at the unique optimum. If any finite code attains it, $s$ is algebraic.
Thus $s=1/\pi$ gives an explicit failure law with no finite optimizer
for every $d\ge2$.
\end{theorem}

\begin{proof}
Put $h=\sqrt{1-s}$, $z=\sqrt{s}$, $x=h/(2z)$ and use the following
unnormalized vectors in $\mathbb R^3$:
\[
 v=(x,1,0),\quad r_0=(1,0,0),\quad
 r_{\pm1}=(h,z,\pm1),\quad r_{\pm2}=(0,1,\pm z).
\]
Write $e_i$ for projection onto $r_i$ and $u_i=e_i v$. Their Gram
matrix (the vectors $v,u_i$) divided by $\|v\|^2$ is feasible by
orthogonality and gives the displayed scores.

Form a symmetric five-by-five matrix $B$ with diagonal $w$ and
nonzero off-diagonal entries given by the unordered pairs
\[
 B_{0,\pm2}=w_0 b/2,\quad B_{\pm1,\mp2}=b/2,\quad B_{1,-1}=(1-s)/b .
\]
With $U$ having rows $u_i^t$, direct multiplication gives
$BU=wv^t$. Thus $B$ kills $U v^\perp$, a plane since $U$ has full
column rank. Its leading minors of orders one through three in the
order $0,1,2,-2,-1$ are $w_0,w_0,(1-s)b^5/(64s^2)>0$.
Also $\sum_i w_i u_i=\theta_*v$, where $\theta_*=b(1+3s)/(4s)$. Hence
\[
 Z=\begin{pmatrix}\theta_*&-w^t\\-w&B\end{pmatrix}
 \quad\text{annihilates}\quad R=\begin{pmatrix}v^t\\U\end{pmatrix}.
\]
It has rank three and is positive semidefinite by the positive definite
three-by-three block and three independent kernel vectors.
Against any feasible Gram matrix $G$, $\operatorname{tr}(ZG)=
\theta_*-w\cdot p$. At equality $G=R M R^t$ for a positive semidefinite
Hermitian $M$. The two rays $r_{i\pm2}$ span $r_i^\perp$, so the
edge zeros force $M r_i$ to lie along $r_i$. Consecutive rays have
nonzero inner product, hence their eigenvalues coincide. Normalization
forces $M=I/\|v\|^2$.

Suppose a finite code attains the optimum. Apply the support projection
argument from Section~\ref{upper}, with encoded Bell vector $\psi$.
All weights are positive, so the projections $P_i$ also attain it.
Uniqueness gives an isometry $T$ taking $v/\|v\|$ to $\psi$ and
$u_i/\|v\|$ to $P_i\psi$. On the basis $u_i,u_{i+2},u_{i-2}$ we have
\[
 P_iT=T e_i=Q_iT,\qquad Q_i=I-(P_{i+2}\vee P_{i-2}),
\]
where the join projects onto the sum of the ranges. The first basis
vector is fixed and the other two are killed. Each $Q_i$ acts
outside $A_i$.

Take the field of real numbers generated over $\mathbb Q$ by $s$
and the real and imaginary parts of all entries of $T,e_i$ and the
local projection matrices for $P_i,Q_i$. Any derivation of this field
extends by killing $\mathrm i$ and commutes with adjoints. Write a dot
for this operation. Differentiating the intertwining identity gives
\[
 \dot e_i=T^*\dot P_iT+[e_i,T^*\dot T].
\]
The first term commutes with $e_i$ because $Q_i$ commutes with
$\dot P_i$ by disjoint support. Its diagonal blocks relative to $e_i$
vanish by differentiating $P_i^2=P_i$, so the term is zero.
The commutator is simultaneous, hence every trace of a word in the $e_i$
has derivative zero. In particular
$\operatorname{tr}(e_0e_1)=(1-s)/2$ forces $\dot s=0$.
If $s$ were transcendental we could include it in a transcendence basis
and differentiate with respect to it. This derivation extends to the
finite algebraic extension in characteristic zero, by implicit
differentiation of minimal polynomials. It gives $\dot s=1$, a
contradiction.
\end{proof}

At $s_*=\sqrt5-2$ all weights are one, $\theta=\sqrt5$, and each
score is $1/\sqrt5$. The adjacent squared overlap is $(3-\sqrt5)/2$.
The explicit examples $s_*+1/(m\pi)$ for positive integers $m$
converge to this law. The argument imposes no contradiction at $s_*$
itself. For uniform weights any random mixture of deterministic
intersecting lists succeeds with probability at most $2/5$, since no
three windows pairwise intersect. For any $2/\sqrt5<c<1$, Theorem~\ref{main} realizes
the constant table $c/\sqrt5$ on these windows, with mean exceeding $2/5$.

\section{A test for the uniform pentagon}
The regular optimizer is familiar from contextuality~\cite{Bharti}.
Locality supplies an extra constraint on every vector in the physical
output support. For a density matrix $\sigma$ on five slots, let
$S_i(\sigma)$ be the set of subset sums of the eigenvalues of its
marginal on $A_i$, counting multiplicity and allowing the empty sum.
Set $p=1/\sqrt5$.

\begin{theorem}\label{support}
Let $\rho$ be the encoder output on maximally mixed input, without
a reference. A mixed encoder is allowed. If $a_*$ is the mean
recovery probability for uniform windows, then for every finite
ensemble decomposition $\rho=\sum_b w_b\sigma_b$,
\[
 \sum_b w_b\max_i\operatorname{dist}(p,S_i(\sigma_b))^2
 \le 43(p-a_*).
\]
In particular, at equality $a_*=p$ every unit vector in the range of
$\rho$ must have a subset of squared Schmidt coefficients summing to
$p$ across each window cut.
\end{theorem}
\begin{proof}
With the support projections of Section~\ref{upper},
$\tr(\rho P_iP_j)=0$ on edges by purifying the encoder. Thus $P_iP_j$
kills the entire support. Purify any positive-weight component to $v$
and put $u_i=P_iv$, $x_i=\|u_i\|^2$, $a=\sum_i x_i/5$, $t=(\sqrt5-1)/2$.
With $j=i+2$, $l=i-2$ define
\[
 f_i=u_i+t(u_j+u_l)-v,\qquad J_i=P_j\vee P_l .
\]
For disjointness adjacency $A$, the eigenvalues of $H=I+tA$ as a multiset are
$1+2t\cos(2\pi k/5)$, so $0\le H\le I/p$. Since
$\langle u,Hu\rangle=5a$, expanding the residual gives
$\sum_i\|f_i\|^2\le5(p-a)/p$.

First, $(1-t)|x_j-x_l|=|\operatorname{Re}\langle u_j-u_l,f_i\rangle|
\le\|J_i f_i\|$, since both $u_j,u_l$ are within $1/2$ of $v/2$.
Writing $\delta_i=x_i-x_{i+1}$ gives
$5(x_i-a)=2\delta_i+\delta_{i+1}-\delta_{i+3}-2\delta_{i+4}$.
Thus $|x_i-a|\le\sqrt{2/5}(\sum_k\|J_k f_k\|^2)^{1/2}/(1-t)$.

Second, $J_i u_i=0$ and $(I-J_i)(I-P_i)v=-(I-J_i)f_i$.
As $J_i$ acts on the complement, the off-diagonal block of the
window marginal relative to $P_i$ is the partial trace of
$-\ket{u_i}\bra{(I-J_i)f_i}$. Its trace norm is at most
$\|(I-J_i)f_i\|$ by duality. Removing both off-diagonal blocks
makes $x_i$ a spectral subset sum. For equal-trace Hermitian matrices
the sum of positive shifts in ordered eigenvalues is at most half the
trace norm of their difference: dominate both matrices by the first
plus the positive part of the second minus the first, and use eigenvalue
monotonicity. Hence $\operatorname{dist}(x_i,S_i(\sigma_b))\le
\|(I-J_i)f_i\|$.

Combining orthogonal parts by Cauchy--Schwarz, with $\eta=p-a$,
\[
 D:=\max_i\operatorname{dist}(p,S_i(\sigma_b))\le\eta+C\sqrt\eta,
 \qquad C^2=\frac5p\left(1+\frac{2}{5(1-t)^2}\right)=15+12\sqrt5 .
\]
For $\eta>0$, $y=D/\sqrt\eta$ satisfies $y^2\le D+Cy\le p+Cy$.
Thus $y<\sqrt{43}$ since $(43-p)^2>43C^2$. The zero case follows
directly. Average over the ensemble, recalling that the average of $a$
dominates $a_*$. Every unit vector in the support can occur with
positive weight, by subtracting its projector times the smallest
positive eigenvalue of $\rho$.
\end{proof}

In particular, even one support vector for which the ratios of the
nonzero Schmidt amplitudes on one cut are all totally real algebraic
rules out equality. Divide the subset-sum equation by one nonzero
squared amplitude to obtain $\sum_{j\in J} a_j^2=p\sum_j a_j^2$
with one ratio $a_j=1$. Extend the embedding $\sqrt5\mapsto-\sqrt5$
to the number field of the ratios and $\sqrt5$. The left hand side
remains nonnegative whereas the right hand side is strictly negative.
This restriction does not exclude arbitrary spectra.

\section{Scope and verification}
The phenomenon here concerns overlapping tensor regions sharing a
single encoding. Nonclosure is also known for other correlation sets,
including five-input bipartite correlations~\cite{DPP}. Those
coordinates and locality conditions differ from ours. We do not
deduce that the finite regions coincide at different message
dimensions, or decide finite saturation in~\cite[eq.~(13)]{AL}.

The companion Lean development concerns Theorem~\ref{main}. Its
three conclusions correspond to \texttt{closure\_physical},
\texttt{strict\_physical} and \texttt{weighted\_supremum\_physical}
in \texttt{Theseus.Slots}. It uses finite Kraus families and
tensor factors indexed by slots. The weighted obstruction and
ensemble estimate are written proofs outside these endpoints.
The research, proofs, formalization, manuscript and internal checks
were developed with AI agents under John Tripodo's direction.
No independent human verification is asserted.


\begin{thebibliography}{9}
\bibitem{AL} M. A. Alhejji, N. Lordi, O. Baraskar, A. Shlosberg and E. Knill,
\emph{Constraints on recovering quantum information after erasure},
\href{https://arxiv.org/abs/2607.17319v2}{arXiv:2607.17319v2} (2026).
\bibitem{AS} R. G. Ahmed and G. Smith, \emph{Distributed monogamy of entanglement
limits quantum channel simulation},
\href{https://arxiv.org/abs/2607.08591}{arXiv:2607.08591} (2026).
\bibitem{Lovasz} L. Lov\'asz, On the Shannon capacity of a graph,
IEEE Trans. Inform. Theory \textbf{25} (1979), 1--7.
\bibitem{CSW} A. Cabello, S. Severini and A. Winter, Graph-theoretic
approach to quantum correlations, Phys. Rev. Lett. \textbf{112} (2014), 040401.
\bibitem{Bharti} K. Bharti et al., Robust self-testing of quantum systems via
noncontextuality inequalities, \href{https://arxiv.org/abs/1812.07265}{arXiv:1812.07265}.
\bibitem{DPP} K. Dykema, V. I. Paulsen and J. Prakash,
Non-closure of the set of quantum correlations via graphs,
\href{https://arxiv.org/abs/1709.05032}{arXiv:1709.05032}.
\end{thebibliography}
\end{document}